\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\GL}{\mathrm{GL}_2(\R)}
\newcommand{\editiondate}{11 November 2026}
\newcommand{\papertitle}{A cubic centering-gap coefficient above one for symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{\editiondate}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A second-order shortening at a corner gives a family of
origin-symmetric decagons near the affine-regular hexagon. We determine
its Banach--Mazur distance and all optimal linear sandwich maps.
Conditional on stated predecessor results, we determine the
unrestricted and centered vertex-index minima by separate scalar
minimizations. On an explicit path with distance excess \(\delta\),
the centering gap is
\(\delta^2/4+((11\sqrt2+4)/16)\delta^3-\delta^{7/2}/2+O(\delta^4)\).
Thus the intrinsic cubic limsup over symmetric decagons is at least
\((11\sqrt2+4)/16>1\).
\end{abstract}
\PaperAssuranceStatus{These results are provisional. The written metric
proof and AI reviews support the exact distance and map classification.
The index and gap proofs also rely on the specified earlier results.
The supplied finite checks test contact expansions and compute the
cubic coefficient by direct subtraction of costs. Treating the claims
as established still requires further
verification of the continuous arguments and of the premises used by
the index proof. Qualified human mathematical examination and formal
proof verification are undocumented.}

\section{The construction and the cubic question}
For an origin-symmetric planar convex body \(K\), write
\(N_K(x)=\inf\{\rho>0:x\in\rho K\}\) for its gauge.
Following Bezdek and Litvak \cite{bl}, the vertex index \(V(K)\) is the
infimum of the total gauge of the extreme vertices of a convex polygon
containing \(K\). Write \(W(K)\) for the same infimum over
origin-symmetric quadrilaterals. With \(e_1=(1,0)\), \(e_2=(0,1)\)
and \(H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}\), use the untranslated
linear sandwich convention
\[
 \delta(K)=d_{\mathrm{BM}}(K,H)-1
   =\inf\{\lambda-1:H\subseteq LK\subseteq\lambda H,\ L\in\GL,\ \lambda\ge1\}.
\]
We study the intrinsic cubic limsup
\begin{equation}\label{eq:limsup}
 C_{10}^{(3)}=\lim_{\varepsilon\downarrow0}
 \ \sup_{\substack{K\ \text{origin-symmetric with ten extreme vertices}\\
                   0<\delta(K)<\varepsilon}}
 \frac{W(K)-V(K)-\delta(K)^2/4}{\delta(K)^3}.
\end{equation}
An earlier perturbed-decagon family gives the lower bound
\((21\sqrt2+2)/32\) \cite[Corollary 1.3]{precursor}.
The present construction moves a pair of opposite vertices
horizontally by order \(h^2\), adjusting their heights to stay on the
same support lines as in the earlier family.

This shortening gives slack in the outer metric strip while keeping
six exact inner and outer contacts. Subtracting those contacts proves
rigidity even for competing maps displaced by much less than \(h\).
The main step for the index is to compare arbitrary enclosing
quadrilaterals with the scalar candidates. In the diagonal orientation,
the two gauge lower bounds for the corners away from the diagonal
have cancelling first derivatives as the other two corners move
transversely to their rays. The latter two gauges penalize such motion.
A comparison with one
fixed octagon excludes the other two orientations. The scalar cost
keeps the same formulas as in the earlier family. The extra strip
slack lets the optimized enclosures approach their containment and
gauge thresholds simultaneously.

Set
\[
 \begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad \tau=r-1,\quad s_0=2-r,\quad B=T/2,\\
 C_*=3+2r,\qquad m_0=T+1/s_0=G+r/2,\qquad z_*=\frac{T^2}{4},\\
 a_* =4+3r,\qquad a_{\mathrm{cap}}=T^2 z_*-G=\frac{9+8r}{4},
 \qquad b_*=\frac{33}{4}-5r .
 \end{gathered}
\]
For \(h>0\) let \(\gamma=G-ah\), \(s=s_0+bh\), \(m=\gamma-1+1/s\),
\(g=r-h\), and define
\begin{equation}\label{eq:body}
 \begin{aligned}
 A&=\frac{1-h^2/(1-\gamma h)}{1+h},&
 D&=1+h-\gamma h A,& v&=(A,D),\\
 z&=(-s,1-s+smh),& w&=(-1+gh,\gamma gh),\\
 K_{h;a,b}&=\conv\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
 \end{aligned}
\end{equation}
Call \(\pm e_1,\pm e_2\) the \emph{anchors}, the four fixed points
used for the enclosure side contacts. Call \(\pm z\) the
\emph{insertion pair}, since deleting them leaves an octagon.
The \emph{split vertices} are \(\pm w\), which are adjacent to and
coalesce with \(\mp e_1\) as \(h\to0\).
The predecessor \cite[\S2]{precursor} uses \(r\) in place of \(g\).
We consider each fixed pair \(a>a_{\mathrm{cap}},\,b>b_*\), and two
varying paths
\begin{equation}\label{eq:paths}
 \begin{array}{ll}
 a=a_*-1,\quad b=b_*+\sqrt h &\text{(trial path)},\\
 a=a_{\mathrm{cap}}+\sqrt h,\quad b=b_*+\sqrt h
                              &\text{(simultaneous threshold path)}.
 \end{array}
\end{equation}
The expansions used below are uniform on bounded closed parameter
rectangles before substituting either path. The small-\(h\) interval
for a fixed pair may depend on the pair.

\begin{theorem}[Exact distance and maps]\label{thm:metric}
In each stated regime, for all sufficiently small \(h>0\),
\(K_{h;a,b}\) has ten distinct extreme vertices and
\(\delta(K_{h;a,b})=h\). With \(M(x,y)=((1+h)x,\gamma h x+y)\),
the optimal sandwich maps are exactly \(\Phi M\) with \(\Phi H=H\).
\end{theorem}

\paragraph{Premises for the index comparison.}
The hexagon and orientation premises come from the author's provisional
AI-assisted preprints. The first premise uses the hexagon value that
corrects the equality at \(6\) asserted in \cite[Remark 2 after Theorem 4.1]{bl}.
\begin{description}
 \item[(H1)] \(V(H)=W(H)=C_*\), and every genuine enclosing pentagon of
 \(H\) costs at least \(6\) \cite[Theorem 1.1 and \S5]{hex}.
 \item[(H2)] Every minimizing quadrilateral of \(H\) has, after cyclic
 labeling, the form \(R^j\overline P(Q,S)\), with
 \(R(x,y)=(x-y,x)\), \(j=0,1,2\), \(Q,S\ge1\), \(Q+S=T\), and
 \[
  \overline P(Q,S)=\bigl((T/r,S/r),(0,Q),(-T/r,-Q/r),(0,-S)\bigr).
 \]
 See \cite[Lemma 3.1]{oct}.
\end{description}
Section~\ref{sec:orientation} states the two additional localized
lower bounds from the proof of \cite[Proposition 4.1]{nolinear}.

Write \(Z=Q+S\) and \(n_u=(-1+mh,1)\).
In the diagonal contact family from \cite[\S3.1]{precursor},
\(p(Q,S)\) is the intersection of the line through \(-Qv,-e_1\)
and the line through \(Sv,e_2\). The contact and cost formulas are
\begin{equation}\label{eq:contact}
 \begin{aligned}
 p(Q,S)&=\frac{\bigl(AS[(A-D)Q-1],\,DQ[1+(A-D)S]\bigr)}{AQ+DS-1},\\
 P(Q,S)&=\bigl(p(Q,S),-Qv,-p(S,Q),Sv\bigr),\\
 F_h(Q,S)&=Z+n_u p(Q,S)+n_u p(S,Q).
 \end{aligned}
\end{equation}
The list \(P(Q,S)\) specifies the four corners in cyclic order.
The corners \(-Qv,Sv\) are the \emph{radial vertices} on the two
rays through \(-v,v\). The other two corners are the \emph{stars}.
In a nearby quadrilateral, a \emph{radial slot} or \emph{star slot}
is the corresponding corner, which may be displaced from the contact
family. The same labels apply to the corresponding corners in
the other two limiting orientations.
A row such as \(n_u\) acts by evaluation on a column. The dependence
of \(F_h\) on \(a,b\) is suppressed.

\begin{theorem}[Exact minima and expansion]\label{thm:indices}
Assume H1, H2 and the two orientation bounds. There is a fixed small
closed interval \(I\) about \(T\) such that, for all sufficiently
small \(h>0\) in each stated regime,
\begin{equation}\label{eq:minima}
 \begin{aligned}
 V(K_{h;a,b})&=\min_{Z\in I}F_h(1,Z-1),\\
 W(K_{h;a,b})&=\min_{Z\in I}F_h(Z/2,Z/2).
 \end{aligned}
\end{equation}
Each scalar minimum occurs at a unique interior radius. For fixed pairs
in the stated region the expansion is
\begin{equation}\label{eq:gap}
 \begin{aligned}
 W(K_{h;a,b})-V(K_{h;a,b})&=\frac{h^2}{4}+c(a,b)h^3+O(h^4),\\
 c(a,b)&=\frac{18+11r}{16}-\frac{s_0a}{8}-\frac{Gb}{8}.
 \end{aligned}
\end{equation}
On the trial path the cubic coefficient is \((17r+10)/32\) and the
next term is \(-Gh^{7/2}/8\). On the simultaneous threshold path the
cubic coefficient is \((11r+4)/16\) and the next term is
\(-h^{7/2}/2\). Both path expansions have remainder \(O(h^4)\).
\end{theorem}

\begin{corollary}\label{cor:bound}
Under the premises of Theorem~\ref{thm:indices},
\[
 C_{10}^{(3)}\ge\frac{11\sqrt2+4}{16}=1.2222718\ldots>1 .
\]
\end{corollary}

\section{Exact finite contacts and rigidity}\label{sec:metric}
Suppress \(a,b\) in \(K_{h;a,b}\).
The rays \(e_1,v,e_2,z,w,-e_1\) are in cyclic order for small \(h\).
Their successive determinants have leading terms \(1,1,s_0,1-s_0,Grh\),
and the first and second quadrants give the claimed order. The rays and
their negatives give a simple polygon in that order. The turns at \(v\)
and \(e_2\) tend to \(1\) and \(s_0\). The turns at \(z,w,-e_1\) are
respectively
\[
 sh\{m-(\gamma-1)g-gmh\},\qquad
 gh\{(\gamma-1)(1-s)-smh\},\qquad
 gh\{D+\gamma(1-A)\}.
\]
Their leading terms are \(\tau h\), \(G(1-s_0)h\) and \(rh\).
The opposite turns are equal, so all ten corners are extreme.

\subsection{The sandwich}
Write \(K_h^M=MK_{h;a,b}\) and \(\sigma=(1+h)s\).
The images of \(e_1,v,e_2,z,-w\) are
\[
 \begin{aligned}
 E&=(1+h,\gamma h),&
 C&=(1-h^2/(1-\gamma h),1+h),& U&=e_2,\\
 J&=(-\sigma,1+h-\sigma),&
 E_w&=((1+h)(1-gh),\gamma h[1-g(1+h)]).
 \end{aligned}
\]
The point \(e_1\) lies on \([E,E_w]\) with weight \(1/[g(1+h)]\)
on \(E_w\). The point \((1,1)\) lies on \([E,C]\) with weight
\((1-\gamma h)/(1+h-\gamma h)\) on \(C\). Both weights are in \((0,1)\)
for small \(h\). Together with \(U\) and symmetry these give
\(H\subseteq K_h^M\).

For the inner supports use
\[
 u_1=(1,-1/\gamma),\qquad u_2=(-h/C_x,1),\qquad
 u_3=(-1+h/\sigma,1).
\]
The limits of the outer and inner evaluations are
\[
 \begin{array}{c|rrr|rrr}
 \text{generator}&x&y&y-x&u_1&u_2&u_3\\ \hline
 E,\ E_w &1&0&-1&1&0&-1\\
 C&1&1&0&1-1/G&1&0\\
 U&0&1&1&-1/G&1&1\\
 J&-s_0&\tau&1&-s_0-\tau/G&\tau&1
 \end{array}
\]
Negation gives the limits at opposite generators. Since
\(s_0+\tau=1\) and \(G>1\), every entry other than \(1,-1\)
has absolute value less than one.

The outer strip equations are \(|x|,|y|,|x-y|\le 1+h\).
Three contacts hold exactly,
\[
 E_x=C_y=J_y-J_x=1+h.
\]
The only potentially tight split strip has expansion
\begin{equation}\label{eq:strip}
 \begin{aligned}
 (E_w)_x-(E_w)_y
 &=1+(\gamma-1)(g-1)h+(\gamma-1)gh^2\\
 &=1+h+(G-a\tau-T)h^2+O(h^3).
 \end{aligned}
\end{equation}
The coefficient \(G-a\tau-T=1-a\tau\) is negative already for
\(a>T\). For \(a\ge a_{\mathrm{cap}}\) it is at most \(-(3+r)/4\).
The first coefficient of \((E_w)_x\) is \(1-r<1\).
At \(E\) the remaining test uses \(E_x-E_y=1+(1-\gamma)h\).
At \(C\), \(0<C_x<1\), and at \(U=e_2\) the strips hold directly.
These checks and the strict limiting bounds in the table give
\(K_h^M\subseteq(1+h)H\).

The inner forms \(u_1,u_2,u_3\) equal one at \(E,E_w\), at \(C,U\),
and at \(J,U\), respectively. The other limiting equalities come
from \(u_3\) at \(-E,-E_w\) and their negatives. At \(-E,-E_w\) the
values are \(1-mh\) and \(1+(1-1/s_0)h+O(h^2)\), both less than
one. Thus the forms support \(K_h^M\), and their values at
\(e_1,e_2,e_2\), respectively, are exactly one for all small \(h\).

\subsection{Subtracting the contacts}
Suppose arbitrarily small \(h_j\) admit competing sandwich maps
\(L_jM\) at factors \(\lambda_j\le 1+h_j\), with \(L_jH\ne H\).
The inclusions \(H\subseteq L_j K_{h_j}^M\subseteq \lambda_j H\)
and \(H\subseteq K_{h_j}^M\subseteq(1+h_j)H\) bound \(L_j,L_j^{-1}\)
uniformly. A subsequential limit \(\Phi\) satisfies \(\Phi H=H\).
Left composition by \(\Phi^{-1}\) preserves both sandwich inequalities.
Put \(L_j'=\Phi^{-1}L_j\), \(d_j=\|L_j'-I\|>0\), and extract a unit-norm
limit \(X=\bigl(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\bigr)\)
of \((L_j'-I)/d_j\).
Subtract the exact contact at each \(h_j\) before dividing by \(d_j\).
The outer rows at \(E,C,J\) and the inner support tests at
\((L_j')^{-1}e_1,(L_j')^{-1}e_2,(L_j')^{-1}e_2\) give
\[
 \begin{gathered}
 x\le0,\qquad q+t\le0,\qquad
 s_0(x-q)+(1-s_0)(t-y)\le0,\\
 q\le Gx,\qquad t\ge0,\qquad t-y\ge0 .
 \end{gathered}
\]
For the inner rows one uses \((L_j')^{-1}=I-d_jX+o(d_j)\).
Here \(x-q\ge(1-G)x\ge0\), so the third row forces \(x=q\) and \(t=y\).
Then the first and fourth rows give \(x=q=0\), and the second and fifth
give \(t=y=0\), contradicting unit norm. The exact subtractions avoid
any comparison of \(d_j\) and \(h_j\).

Thus every map at factor at most \(1+h\) is \(\Phi M\) with \(\Phi H=H\).
Such maps have least factor \(1+h\), since \(E\) lies on its outer
boundary and a symmetry preserves the gauge of \(H\).
A smaller infimum would supply a map at a strictly smaller factor.
This proves Theorem~\ref{thm:metric}.

\section{Lower comparisons for actual enclosures}\label{sec:lower}
The signed facet forms of \(K=K_{h;a,b}\) come from
\[
 \begin{gathered}
 n_0=(1,(1-A)/D),\qquad n_1=((1-D)/A,1),\\
 n_u=(-1+mh,1),\qquad n_\ell,\qquad n_4=(-1,1/\gamma).
 \end{gathered}
\]
Here \(n_u\) has value one at \(e_2,z\), \(n_\ell\) at \(z,w\),
and \(n_4\) at \(w,-e_1\). Each gauge is the maximum of the absolute
values of these forms. The facet orders follow from Section~\ref{sec:metric}.

\subsection{Attainment and localization}
The centered trial of Section~\ref{sec:attainment} has cost tending to
\(C_*<6\). Every extreme vertex of an enclosure has gauge at least one
because \(\operatorname{int}K\) lies in the interior of the enclosure.
For an enclosing triangle with vertices \(p_i\), let \(\lambda_i>0\)
be the barycentric coordinates of the origin. Since
\(-p_i/N_K(p_i)\in K\), its \(i\)-th barycentric coordinate
\(\lambda_i-(1-\lambda_i)/N_K(p_i)\) is nonnegative.
Summing \(N_K(p_i)\ge 1/\lambda_i-1\) gives a cost of at least six.

For small \(h\), a minimizing sequence for \(V\) can therefore be
taken with four or five vertices. A common outer radius of the bodies
bounds all vertices of bounded gauge. A subsequential limit of such
lists gives an enclosure. Deleting duplicate or redundant slots can
only lower its cost, so the infimum is attained. For \(W\), opposite
pairs persist on passage to the limit and the common inball forces
a genuine centered quadrilateral.

As \(h\to0\) the gauges converge uniformly on bounded sets by the common
inball. The limiting list of any sequence of minimizing enclosures
contains \(H\) and has total cost at most \(C_*\). Each slot has gauge
at least one in the limit. Deleting a redundant or duplicate slot would
produce a cost below \(C_*\), contradicting H1. A genuine limiting
pentagon is excluded by H1. Thus H2 localizes both kinds of minimizer
to the three compact quadrilateral families. The diagonal orientation
in \eqref{eq:contact} has limiting family \(j=2\). Its two other
orientations are treated in Section~\ref{sec:orientation}.

\subsection{Transverse cancellation in the diagonal orientation}\label{sec:cancel}
Label a nearby actual quadrilateral counterclockwise as
\((u,q,\widetilde u,t)\). In its limiting contact configuration
\(P(Q_0,S_0)|_{h=0}\), these slots match
\(p(Q_0,S_0),-Q_0v,-p(S_0,Q_0),S_0v\), respectively, evaluated at
\(h=0\). For the actual radial slots let
\[
 Q=-\frac{q_x+q_y}{A+D},\quad S=\frac{t_x+t_y}{A+D},\qquad
 \xi=(n_0-n_1)q,\quad\zeta=(n_0-n_1)t .
\]
Set \(d_h=AD/[(A+D)(A+D-1)]\).
Then \(q=-Qv+d_h\xi(1,-1)\) and \(t=Sv+d_h\zeta(1,-1)\).
At the limiting radial slots the other three facet forms have strict
gaps from the signed axis forms. With
\(\alpha_h=A/(A+D)\) and \(\beta_h=D/(A+D)\), the actual gauges are
\begin{equation}\label{eq:radial}
 \begin{aligned}
 N_K(q)&=Q+\max(-\alpha_h\xi,\beta_h\xi),\\
 N_K(t)&=S+\max(\alpha_h\zeta,-\beta_h\zeta).
 \end{aligned}
\end{equation}
Both coefficients are between \(1/3\) and \(2/3\) for small \(h\).
The radial gauge sum is at least \(Z+(|\xi|+|\zeta|)/3\).
The upper bounds \(Q+|\xi|\) and \(S+|\zeta|\), together with the
lower bound one for actual vertices, also give
\[
 (1-Q)_+\le|\xi|,\qquad (1-S)_+\le|\zeta|,
 \qquad x_+=\max(x,0).
\]

Containment of the two anchors \(-e_1,e_2\) gives the necessary
componentwise side inequalities
\[
 \mathcal Uu\ge \binom{-q_y}{t_x},
 \qquad \mathcal U=\begin{pmatrix}q_y&-q_x-1\\1-t_y&t_x\end{pmatrix}.
\]
Indeed the sides from \(u\) to \(q\) and from \(t\) to \(u\) put the
respective anchors on their left. At \(h=\xi=\zeta=0\),
\(\det\mathcal U=1-Z\) and \(n_u=(-1,1)\) is the sum of the rows with weights
\(1/(Z-1)\). The weights solving \(n_u=\omega\mathcal U\) stay positive on a
uniform neighborhood of the compact equality segment. Thus, with
\(\pi(q,t)=\mathcal U^{-1}(-q_y,t_x)^{\mathsf T}\), the two star gauges are
bounded below by \(n_u\pi(q,t)\) and \(n_u\pi(-t,-q)\).
The two equations defining \(\pi(q,t)\) give the lines through
\(q,-e_1\) and \(t,e_2\). Consequently
\(\pi(-Qv,Sv)=p(Q,S)\) and \(\pi(-Sv,Qv)=p(S,Q)\), as in
\eqref{eq:contact}.

Writing \(L=Z-1\), differentiation at \(h=\xi=\zeta=0\) gives
\[
 d(n_u\pi(q,t))=
  \frac{Q-1/2}{L^2}\,d\xi+\frac{S-1/2}{L^2}\,d\zeta.
\]
For example, this follows by differentiating
\(\mathcal U\pi=(-q_y,t_x)^{\mathsf T}\)
and applying the two limiting weights. Exchanging \(Q,S\) and sending
\((\xi,\zeta)\) to \((-\zeta,-\xi)\) gives the negative differential
for the other star. The cancellation of these limiting derivatives
uses only \(Z\ne1\), so it holds on the entire equality segment and
for nearby radii.
Choose an outer neighborhood where the two partial derivatives of
the star sum are bounded by \(1/6\) in absolute value. Use a smaller
neighborhood whose straight transverse segments to zero stay inside
the outer one. At zero transverse displacement the two intersections
are the two stars of \eqref{eq:contact}. Integrating and adding
\eqref{eq:radial} gives
\begin{equation}\label{eq:transverse}
 \operatorname{cost}_K(P)\ge F_h(Q,S)+\frac{|\xi|+|\zeta|}{6}.
\end{equation}
The zero-transverse intersection here is a lower comparison, so its
containment need only be established for the attaining branches.

At fixed \(Z\), the derivative of \(F_h\) in \(QS\) is positive and
\(O(h^2)\) on a fixed neighborhood of the equality segment by
\eqref{eq:productderivative} below. If \(Q,S\ge1\),
\(QS-(Z-1)=(Q-1)(S-1)\ge0\). If \(Q<1\), then \(S>1\)
and a saving relative to \(F_h(1,Z-1)\) is bounded by
\(Ch^2(1-Q)\), which \eqref{eq:transverse} absorbs. The same argument
handles \(S<1\). The comparisons take place over product intervals
inside the uniform derivative neighborhood after shrinking the
localization neighborhood if necessary. Thus every nearby actual
quadrilateral costs at least \(F_h(1,Z-1)\). For a centered
quadrilateral \(S=Q\), so its cost is at least \(F_h(Z/2,Z/2)\).

\subsection{Excluding the other two orientations}\label{sec:orientation}
Remove the insertion pair \(\pm z\). The remaining octagon is within
\(O(h^2)\) in Hausdorff distance of
\[
 K_h^0=\conv\{\pm e_1,\pm e_2,\pm(1-h,1-Th),\pm(-1+rh,2Th)\}.
\]
This follows from \(A=1-h+O(h^3)\), \(D=1-Th+O(h^2)\) and the split
coordinates. A common inball gives \(K_h^0\subseteq(1+Ch^2)K\).
The old axis forms differ from \(n_0,n_1\) by \(O(h^2)\).
Write \(\lambda_{\mathrm{long}}=(-1+Gh+O(h^2),1)\) for the old
long-edge form through \(e_2\), and
\(\lambda_{\mathrm{short}}=(-1,1/G)\) for the old short form.
For the new lower form, division of the two incidence numerators
\[
 w_y-z_y=-\tau+(T+b)h+O(h^2),\qquad
 z_x-w_x=\tau-(b+r)h+O(h^2)
\]
by \(\det(z,w)=\tau-(1+b)h+O(h^2)\) gives
\[
 n_\ell=(-1+Gh,1-h)+O(h^2).
\]

At the star slots of \(j=0,1\) the unique unsigned limiting gauge
is the \(x\)-axis form for \(j=0\) and the \(y\)-axis form for \(j=1\).
The old axis forms are dominated by the matching new absolute forms
up to \(O(h^2)\) at every bounded slot. At a radial slot \(p\) near
the \(e_2\) ray, the old short form has a strict limiting gap.
The remaining comparisons for the old forms are
\[
 \begin{aligned}
 |\lambda_{\mathrm{long}}p|
 &\le |n_u p|+Ch|p_x|
 &&\text{near the \(e_2\) ray},\\
 |\lambda_{\mathrm{long}}p|
 &\le |n_\ell p|+C(h^2+h|p_y|)
 &&\text{near the \(-e_1\) ray},\\
 |\lambda_{\mathrm{short}}p|
 &\le |n_4p|+Ch|p_y|
 &&\text{near the \(-e_1\) ray}.
 \end{aligned}
\]
The first estimate uses equality of the \(y\)-coefficients. For the
next two estimates the \(x\)-coefficients agree to order \(h\).
Symmetry handles the opposite slots. The new maximum includes all
of these comparison forms, as well as \(n_u\) near \(-e_1\).
Therefore \(N_{K_h^0}(p)\le N_K(p)+O(h^2)+O(h)|p_\perp|\),
where \(p_\perp\) is the vanishing transverse coordinate along a
localizing sequence at a radial slot. The error is \(o(h)\), and it
is \(O(h^2)\) at a star slot. Dilation changes the bounded old costs
by \(O(h^2)\).

The two imported inequalities at this fixed octagon are
\[
 \operatorname{cost}_{K_h^0}(P^0)\ \ge\
 C_*+\kappa_jh-C_jh^2,\qquad
 \kappa_0=BT,\qquad \kappa_1=B(r-3).
\]
For each \(j=0,1\) the bound holds for every actual enclosing
quadrilateral \(P^0\) in a fixed neighborhood of the entire
orientation-\(j\) equality family, with \(C_j\) independent of the
quadrilateral and of small \(h\). The octagon is exactly normal
form (13) of \cite{nolinear} with parameters \((-1,-T,r,2T)\).
They lie in its strict generic cone \(0<r<2T\).
The conclusion in \cite[\S4.3]{nolinear} is stated for actual
minimizers. We use the localized inequalities from within the proof
of Proposition 4.1, before minimization. Its Lemma 3.1 supplies the
transverse comparison for nearby actual quadrilaterals.
Equations (18) and (20) retain both contact choices in orientation
zero. In orientation one, \S4.2 clips the full lower function to
the bounded plateau before applying (21)--(22). Both steps bound
the first-order cost throughout a fixed neighborhood. Equations
(11)--(12) control arbitrary radial drift by completing a square.
Substitution in (15) gives \(\kappa_0,\kappa_1\) above. This use of
the proof, also made in \cite[\S3.3]{precursor}, applies to
\(P^0=(1+Ch^2)P\) for any localizing sequence of actual
enclosures \(P\) of \(K\).

The one-sided gauge transfer gives
\(\operatorname{cost}_K(P)\ge C_*+\kappa_j h-o(h)\).
The centered diagonal trial below has first coefficient \(-BT\).
Both competing gaps are positive,
\(\kappa_0+BT=3+2r\) and \(\kappa_1+BT=1\).
Consequently neither competing orientation contains a minimizing
sequence for \(V\) or \(W\).

\section{Attainment at the optimized radii}\label{sec:attainment}
On a small fixed closed interval \(I\) about \(T\), the endpoint and
centered scalar functions in \eqref{eq:minima} have common constant
and first-order terms
\[
 F_0(Z)=Z+\frac{2Z}{Z-1},\qquad
 f_1(Z)=\frac{Z[G-m_0(Z-1)]}{(Z-1)^2}.
\]
The functions are jointly analytic in \(h,a,b,Z\) there. The derivative
\(F_0'(T)=0\), the curvature \(F_0''(T)=r>0\), and
\(-f_1'(T)/r=z_*\). Shrink \(I\) so the curvature is positive and
the derivatives at the two endpoints have opposite signs. These
properties persist for small \(h\), uniformly on bounded closed
parameter rectangles. The unique interior minimizing radii satisfy
\begin{equation}\label{eq:radii}
 Z_e=T+z_*h+O(h^2),\qquad Z_c=T+z_*h+O(h^2).
\end{equation}

\subsection{Containment and the optimized cap}
At \(h=0\), the limits of \(P(Q,S)\) at the two branches have
\(Q,S\ge1\) and \(Q+S=T\). Their four successive turns, starting
with \(p\), are \(Z^2/L,\ Z^2(2Q-1)/L^2,\ Z^2/L,\ Z^2(2S-1)/L^2\)
with \(L=Z-1\). The four anchors lie in the relative interiors of the
successive sides through \(-e_1,-e_2,e_1,e_2\), with respective limiting
interpolation parameters \(1/Z,L/Z,1/Z,L/Z\).
Thus \(P(Q,S)\) stays strictly convex with those genuine side
incidences. Its origin is interior. The pair \(\pm v\) lies on
the radial segments since \(Q,S\ge1\). The limits of \(\pm z\)
are interior points of edges between anchors on different sides,
so their side residuals have strict limiting slack.

The only additional zero-limit side tests are \(w\) at the side
through \(-e_1\) and its negative at the side through \(e_1\).
With \(p=p(Q,S)\) and \(\widetilde p=-p(S,Q)\), subtract the anchor
incidences to obtain
\[
 \begin{aligned}
 \det(-Qv-p,w-p)&=\frac{AghZ\{\gamma-Q(\gamma A-D)\}}{AQ+DS-1},\\
 \det(Sv-\widetilde p,-w-\widetilde p)
      &=\frac{AghZ\{\gamma-S(\gamma A-D)\}}{AS+DQ-1}.
 \end{aligned}
\]
All prefactors and \(\gamma A-D\) are positive for small \(h\), so
the exact cap is
\begin{equation}\label{eq:cap}
 Q,S\le\frac{\gamma}{\gamma A-D}
   =r+\frac{G+a}{T^2}h+O(h^2).
\end{equation}
The short endpoint radius and the centered radii have fixed slack.
The cap minus the optimized long radius \(Z_e-1\) is
\[
 \frac{a-a_{\mathrm{cap}}}{T^2}h+O(h^2).
\]
It is positive for fixed \(a>a_{\mathrm{cap}}\) and on the trial path.
On the simultaneous threshold path the margin is
\(h^{3/2}/T^2+O(h^2)>0\).

\subsection{The optimized near-tied gauge}
At the star \(p(Q,S)\) the limiting signed competitors are
\(n_u,n_\ell\). Both coordinates of \(p\) have strict signs
\(p_x<0<p_y\) in the limit, so the axis forms and the short
form with \(y\)-coefficient \(1/G\) have strict limiting gaps
from \((-1,1)p\). Negation gives the corresponding opposite star.
As the two competing forms equal one at \(z\), their difference is
\(n_u-n_\ell=k(z_y,s)\). At \(w\),
\[
 (n_u-n_\ell)w=h\{g(\gamma-1)-m\}+gmh^2=-rh/2+O(h^2),
 \qquad (z_y,s)w\longrightarrow-\tau .
\]
Thus \(k=Gh/2+O(h^2)>0\).
At the limiting stars the sign of \((z_y,s)p(Q,S)\) is the sign of
\(s_0Q-\tau S\). This is strictly positive at the two centered stars
and at the exchanged endpoint star. At \(Q=1,\ S=Z_e-1\),
the numerator of \((z_y,s)p(1,S)\) over \(A+DS-1\) is
\[
 z_y AS[(A-D)-1]+sD[1+(A-D)S]
   =(Tb-\tau z_*+2-3r)h+O(h^2)=T(b-b_*)h+O(h^2).
\]
Here \(z_y=\tau+(T-b)h+O(h^2)\), \(A-D=rh+O(h^2)\), and
\(S=r+z_*h+O(h^2)\). The actual gauge difference is
\begin{equation}\label{eq:gauge}
 (n_u-n_\ell)p(1,Z_e-1)
   =\frac{T^2}{2}(b-b_*)h^2+O(h^3).
\end{equation}
It is positive for fixed \(b>b_*\), and on either path the positive
term of order \(h^{5/2}\) dominates the uniform \(O(h^3)\) error.
The radial gauges are \(Q,S\) because \(v\in\partial K\).
Both scalar optima therefore give feasible enclosures of the claimed
costs. In particular the centered one has value
\(C_*-BT h+O(h^2)\) since \(f_1(T)=-BT\).
This supplies the trial used in Section~\ref{sec:lower}. Together
with its lower comparisons, this proves \eqref{eq:minima}.

\section{Cubic coefficient and separate optimization}\label{sec:cubic}
Let \(\Pi=QS,\ \ell=A-D,\ \theta=1-mh\). Adding the two fractions
in \eqref{eq:contact} gives \(F_h=Z+(N_0+N_1\Pi)/(L_0+L_1\Pi)\), with
\[
 \begin{aligned}
 N_0&=Z^2(\theta A^2+D^2)-Z(\theta A+D),&
 N_1&=(A+D)Z\ell(D-\theta A),\\
 L_0&=ADZ^2-(A+D)Z+1,& L_1&=\ell^2 .
 \end{aligned}
\]
The denominator is the product of the two anchor denominators and
is bounded away from zero on the comparison neighborhood. In
particular,
\begin{equation}\label{eq:productderivative}
 \partial_\Pi F_h
 =\frac{N_1L_0-N_0L_1}{(L_0+L_1\Pi)^2}
 =h^2 k_2(Z)+h^3 k_3(Z)+O(h^4).
\end{equation}
The terms through cubic order are independent of \(\Pi\) because
\(N_1,L_1=O(h^2)\) and \(\Pi\) first affects the denominator at
order \(h^2\). To compute them, put \(m_1=-a-b/s_0^2\).
Using \(A=1-h+O(h^3)\) and \(D=1-Th+(G+a)h^2+O(h^3)\)
gives the coefficients below, where the second subscript is the
power of \(h\):
\[
 \begin{aligned}
 N_{0,0}&=2Z(Z-1),&
 N_{0,1}&=-Z^2(m_0+2G)+Z(m_0+G),\\
 L_{0,0}&=(Z-1)^2,&L_{0,1}&=-GZ(Z-1),\\
 L_{1,2}&=2,&L_{1,3}&=-2r(G+a),\\
 N_{1,2}&=2Zr(m_0-r),\\
 N_{1,3}&=Z\bigl\{-Gr(m_0-r)+2r(G+a+m_1-m_0)\\
        &\hphantom{=Z\bigl\{}-2(G+a)(m_0-r)\bigr\}.
 \end{aligned}
\]
Substitution yields
\[
 \begin{gathered}
 k_2(Z)=\frac{2Z[r(m_0-r)(Z-1)-2]}{(Z-1)^3},
 \qquad k_2(T)=T^2,\qquad k_2'(T)=-G,\\
 k_3(T)=\frac{13+9r}{2}-\frac{G}{2}a-\frac{10+7r}{2}b .
 \end{gathered}
\]
The positive \(k_2(T)\) gives the uniform sign used in
Section~\ref{sec:cancel}.

At the common trial radius \(Z_*=T+z_*h\), integrate
\eqref{eq:productderivative} over the product interval
\([Z_*-1,Z_*^2/4]\). Its width is
\(\tau^2/4+\tau z_*h/2+O(h^2)\). This gives the quadratic
coefficient \(T^2\tau^2/4=1/4\) and cubic coefficient
\[
 \frac{\tau^2}{4}\{k_3(T)-Gz_*\}+\frac{\tau z_*T^2}{2}
 =\frac{18+11r}{16}-\frac{s_0a}{8}-\frac{Gb}{8}.
\]
By \eqref{eq:radii}, each branch's own stationary radius differs
from \(Z_*\) by \(O(h^2)\). Taylor expansion about its own stationary
point, using bounded curvature, changes its value by \(O(h^4)\).
This proves \eqref{eq:gap} with uniform remainder before either path
is substituted.

At \((a_*-1,b_*)\) the coefficient is \((17r+10)/32\), and
the trial drift contributes \(-Gh^{7/2}/8\).
At \((a_{\mathrm{cap}},b_*)\) the coefficient is \((11r+4)/16\),
and the two drifts on the simultaneous threshold path contribute
\(-(s_0+G)h^{7/2}/8=-h^{7/2}/2\). Theorem~\ref{thm:metric}
gives \(\delta=h\) along these genuine decagons. The quotient in
\eqref{eq:limsup} therefore tends to \((11r+4)/16\) on the
simultaneous path, proving Corollary~\ref{cor:bound}.

For the lower bound in that corollary it suffices to use the centered
lower comparison for \(W\), the feasible endpoint upper comparison
for \(V\), and the exact metric. Within the index comparison the
thresholds \(a_{\mathrm{cap}},b_*\) enter through endpoint feasibility.

\Needspace{8\baselineskip}
\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The conclusions hold for all sufficiently small \(h>0\) in the
specified regimes. Below \(a_{\mathrm{cap}}\) the optimized long
endpoint radius fails the cap test \eqref{eq:cap}, and below \(b_*\)
the other gauge wins at the near-tied star. Fixed threshold equalities
require further sign analysis. These are thresholds of the displayed
comparison. Other branches or second-order deformations could improve
the lower bound. An effective small-\(h\) cutoff and the sharp upper
value of \(C_{10}^{(3)}\) remain open.

\paragraph{Research standard, status and verification.}
These provisional analytic candidates follow the author's own published
\emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R),
version 2.6, editorial edition 2 \cite{aimr}, and its organization and
readability companion \cite{guide}. The exact distance uses the contact
inequalities and compactness. The minimum reductions and cubic bound
also use H1, H2 and the cited orientation inequalities. The Verification
and Reproducibility Report and Public Research Assurance Record map
the written argument, imports and finite checks to each claim.

\paragraph{AI assistance and actual human assessment.}
The author directed the investigation and is responsible for the
manuscript and corrections. Codex developed the candidate geometry,
minimization proof and exact checker and drafted the text and support.
ChatGPT provided briefed adversarial AI review of the RP1 proof note
and reported reconstructing its arguments and running additional
finite checks. Claude (Anthropic) provided final-cycle adversarial
AI review of the preceding manuscript. The Verification and
Reproducibility Report identifies the two reviews and their limits.
The support includes a record of the ChatGPT review. Its full report
and return archive are outside the support.
The author's extent of technical examination, qualified human
mathematical examination and formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The support ZIP contains the Python and SymPy code for the exact finite
checks. Start with its \texttt{README.md} for the offline replay
instructions and the Verification and Reproducibility Report.
\par\smallskip\noindent{\small
\nolinkurl{PLANAR_DECAGON_CUBIC_SPLIT_SUPPORT_V1_20261111.zip}\\
\nolinkurl{report/PLANAR_DECAGON_CUBIC_SPLIT_VERIFICATION_REPORT_V1_20261111.pdf}}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Third-party material
retains its own terms. Please identify the edition and affected
statement when reporting a correction at \url{https://tally.so/r/XxVr7O}.
Released editions are preserved and substantive corrections are linked
to the affected edition under the procedure in \cite{aimr}.

\Needspace{9\baselineskip}


\begin{thebibliography}{99}
\bibitem{bl}
K. Bezdek and A. E. Litvak, \emph{On the vertex index of convex bodies},
Adv. Math. \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
\bibitem{precursor}
R. Barritz, \emph{An improved cubic centering-gap lower bound for symmetric
decagons}, Version 1, 11 November 2026.
\href{https://doi.org/10.5281/zenodo.24138804}{doi:10.5281/zenodo.24138804}.
\bibitem{hex}
R. Barritz, \emph{The vertex index of the affine-regular hexagon},
Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{oct}
R. Barritz, \emph{Symmetric octagons with vertex index above the hexagonal
value}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{nolinear}
R. Barritz, \emph{No linear centering gap for octagons near an affine-regular
hexagon}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23924824}{doi:10.5281/zenodo.23924824}.
\bibitem{aimr}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R)}, version 2.6, editorial edition 2 (2026).
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R. Barritz, \emph{Organization and readability of mathematical papers prepared
with AI}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}